\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Compactness of bilinear averages along smooth curves},
pdfauthor={Ziming Wang},
pdfsubject={A criterion for the nonlinear Roth average on the real line},
pdfkeywords={Bilinear averages, compactness, nonlinear Roth theorem, oscillatory integrals, Rajchman measures}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T_L}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\nn}[1]{\left\|#1\right\|}
\newcommand{\av}{\mathbb E}

\newcommand{\KK}{\mathrm{K}}
\newcommand{\DD}{\mathrm{D}}

\begin{document}
\title{\bfseries\Large Compactness of bilinear averages along smooth curves%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 42B20. Secondary 42A38, 42B15.\endgraf
\textit{Key words and phrases.}\ Bilinear averages, compactness, nonlinear Roth theorem,
oscillatory integrals, Rajchman measures.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
We give a necessary and sufficient condition for local $L^2$ compactness
of the bilinear average associated with $x,x+y,x+\alpha(y)$ on the real line.
All level sets are measured where the averaging weight is nonzero.
If the derivative of $\alpha$ has no level set of positive measure,
compactness is equivalent to the absence of a relation
$e^{c\alpha(y)}=Ae^{cy}+B$ with $cAB\ne0$ on a set of positive measure.
For a general smooth map the remaining tests involve only the
positive-measure level sets of its derivative. They are
specified roots of finite weighted sums of products of oscillatory integrals
in intervals of width comparable to $N^\rho$ at frequency $N$, for any
fixed $0<\rho<1$.
We also characterize decay in the first input and give two smooth curves
for which every fixed linear projection has Fourier decay, but only one
of the averages is compact.
}
\end{minipage}
\end{center}

\begingroup
\fontsize{10pt}{11.6pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
\addpenalty{-\@highpenalty}\vskip 5.5pt\relax
\begingroup\bfseries\@dottedtocline{1}{0pt}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup

\Needspace{14\baselineskip}
\section{Introduction}

\subsection{Background and motivation}
Let $\alpha:\R\to\R$ be smooth and let $\tau\in C_c^\infty(\R)$ be fixed.
Consider
\begin{equation}\label{operator}
 T(f,g)(x)=\int_{\R}f(x+\alpha(y))g(x+y)\tau(y)\,dy.
\end{equation}
In the final remarks of his paper on nonlinear Roth configurations,
Bourgain~\cite{B} deduced compactness for $\alpha(y)=y^2$ from a smoothing
estimate. He then asked for which smooth maps the compactness property
holds. We use the following formulation, corresponding to the projective
tensor product in the linearization of the bilinear map.
\begin{itemize}
\item[$(\KK)$] The image of the two unit balls of $L^2(\R)$ under $T$,
restricted to $[0,1]$, is relatively compact in $L^2[0,1]$.
\end{itemize}
This is equivalent to compactness of the linearization because the closed
absolutely convex hull of a compact set in a Banach space is compact.
Indeed a finite net for the set gives an approximation by a bounded set
in a finite dimensional space. The tensor symbol in the
\href{https://archives.ihes.fr/files/original/c8f21f2cb4cb7121c0dbea9683373117.pdf#page=15}{original preprint,
p.~14, remarks (1)--(2)} carries no norm subscript. We explain the distinction
from a Hilbert tensor product in Section~\ref{sec:reduction}.

We also consider two estimates. For $r=1,2$ write $(\DD_r)$ for the property
that for each compact interval $Q$,
\begin{equation}\label{decay}
 \sup_{\substack{\nn f_2,\nn g_2\le1\\
                  \widehat f=0\ \text{on }(-N,N)}}
 \nn{T(f,g)}_{L^r(Q)}\longrightarrow0\quad(N\to\infty).
\end{equation}
Here the two input norms are on $\R$. For $\alpha(y)=y$, the average
is a convolution of $fg$ with a smooth kernel, so $(\KK)$ holds.
Opposite modulations of the inputs leave $fg$ unchanged and obstruct
\eqref{decay} for nonzero $\tau$.

The obstruction by cancellation of phases belongs to the theory of
trilinear compensated compactness of Joly, M\'etivier and Rauch~\cite{JMR}.
For the parabola, Durcik and Roos~\cite{DR} gave a proof of a quantitative
trilinear smoothing inequality by methods of additive combinatorics.
Christ and Zhou~\cite{CZ} obtained trilinear estimates for analytic
projections and identified the affine and exponential relations in the
translation setting. See in particular Theorem~2.2 and Lemma~2.3 of
\href{https://arxiv.org/pdf/2203.16725v2#page=6}{their preprint}.
Hsu and Lin~\cite{HL} studied a two-dimensional corner configuration.
In that geometry the inputs are translated in different coordinate directions.

A recent problem sheet~\cite[Section~3]{Bank} distinguishes $(\KK)$ from
$(\DD_1)$ and reports a sufficient condition based on a fourfold integral
and its Jacobian. It assumes that $\alpha'\ne0,1$ almost everywhere and
that $\alpha''/(\alpha'(\alpha'-1))$ has no level set of positive measure
on $\{\tau\ne0\}$. The sheet also records the failure of an interval-only
criterion for smooth maps. We use the fourfold integral in two different
coordinate systems. An additive argument on measurable sets makes the
combined test exact off the positive-measure level sets of $\alpha'$.
The analysis on these level sets is separate.

\subsection{Main results}
Set $U=\{\tau\ne0\}$ and define
$$
 E_a=\{y\in U:\alpha'(y)=a\},\quad
 \mathcal A=\{a\in\R:|E_a|>0\}.
$$
The set $\mathcal A$ is countable. Consider the condition
\begin{equation}\label{X}
 \left|\{y\in U:e^{c\alpha(y)}=Ae^{cy}+B\}\right|=0
       \quad\text{for all real }c,A,B\text{ with }cAB\ne0.
\end{equation}

\begin{theorem}\label{nonatomic}
If $\alpha\in C^1$ and $\mathcal A$ is empty, then $(\KK)$, $(\DD_1)$
and $(\DD_2)$ are each equivalent to \eqref{X}.
\end{theorem}

For the general case we specify finite tests using only one-dimensional
integrals. The zero weight gives all three properties. Assume $\tau\ne0$
and choose
$$
 L>100\left(1+\max_{y\in\supp\tau}(|y|+|\alpha(y)|)\right).
$$
For dyadic $N$ set $W_N=\lceil N^\rho\rceil$, where $0<\rho<1$.
For an integer $n$ with $N\le|n|<2N$, use the two sets of integers
$$
 I_n=\{r:|r-n|\le W_N\},\quad
 J_{a,n}=\{s:|s+an|\le(2+|a|)W_N\}.
$$
Write $I=I_n$, $J=J_{a,n}$ and $d=|I|+|J|$. For $a\in\mathcal A$ form
\begin{equation}\label{entries}
 b_a(r,s)=\int_{E_a}\tau(y)
        \exp\left(\frac{2\pi i}{L}(r\alpha(y)+s y)\right)\,dy .
\end{equation}
For $H\subset\Z$ introduce formal variables $X_r,Y_s$ and their conjugates,
and expand the $d$th power of
\begin{equation}\label{form}
 P_{a,n,H}(X,Y)=\sum_{m\in H}
 \left|\sum_{\substack{r\in I,\,s\in J\\ r+s=m}}b_a(r,s)X_rY_s\right|^2 .
\end{equation}
Keep only coefficients of $X^u\overline X^uY^v\overline Y^v$.
Multiply each by
$$
 \frac{\prod_{r\in I}u_r!\prod_{s\in J}v_s!}
 {\prod_{i=0}^{d-1}(|I|+i)(|J|+i)}.
$$
Let $F_a(n,H)$ be the $1/(2d)$ power of their weighted sum. The sum is
nonnegative by Lemma~\ref{moment}. The test uses no optimization over
functions. The size of the expansion can be large.

\begin{theorem}\label{general}
Let $\alpha$ be smooth. Put $H_R=\{m\in\Z:|m|>R\}$.
\begin{enumerate}
\item Each of $(\DD_1)$ and $(\DD_2)$ holds if and only if \eqref{X}
holds and, for every $a\in\mathcal A$,
\begin{equation}\label{all}
                \lim_{|n|\to\infty} F_a(n,\Z)=0 .
\end{equation}
\item Property $(\KK)$ holds if and only if \eqref{X} holds,
\eqref{all} holds for every $a\in\mathcal A\setminus\{1\}$, and,
when $1\in\mathcal A$,
\begin{equation}\label{one}
             \lim_{R\to\infty}\limsup_{|n|\to\infty} F_1(n,H_R)=0 .
\end{equation}
\end{enumerate}
Any one choice of $L$ and $\rho$ as above suffices.
\end{theorem}

Theorem~\ref{general} reduces all frequency tests to pieces of the curve
where the slope is constant on a set of positive measure. No uniformity
in $a$ is required. The tests also work for $C^1$ maps with a width
$W_N=o(N)$ depending on the modulus of continuity of $\alpha'$
as specified in Section~\ref{sec:packets}. A qualitative limit remains
even for one slope. We do not obtain a finite stopping rule.

A finite measure is called Rajchman if its Fourier transform vanishes
at infinity. When $(\KK)$ holds, $(\DD_1)$ is equivalent to the Rajchman
property of the image of $|\tau(y)|\,dy$ under $y\mapsto\alpha(y)-y$.
Proposition~\ref{weak} proves this assertion. Without compactness, even
testing all fixed slopes can be insufficient.

\begin{theorem}\label{examples}
There are two smooth functions $\alpha_+,\alpha_-:\R\to\R$ with derivatives
at least two and a compact nowhere dense set $E\subset[0,1]$ of measure
$1/2$ with the following properties.
\begin{enumerate}
\item In $[0,1]$ both derivatives equal two precisely on $E$.
All higher derivatives vanish there. Neither function agrees on a set of
positive measure in $[0,1]$ with an affine function or an exponential
model in \eqref{X}.
\item For each fixed real $b$, the image of Lebesgue measure on $[0,1]$
under $y\mapsto\alpha_\pm(y)-by$ is Rajchman for both functions.
\item For every nonnegative $\tau\in C_c^\infty((0,1))$ with
$\int_E\tau>0$, all three properties hold for $\alpha_+$ and all three
fail for $\alpha_-$.
\end{enumerate}
\end{theorem}

\subsection{Organization}
Section~\ref{sec:reduction} localizes the three properties and compares
them. Section~\ref{sec:four} proves Theorem~\ref{nonatomic}.
Section~\ref{sec:packets} proves Theorem~\ref{general}.
Sections~\ref{sec:positive} and~\ref{sec:negative} construct the two
examples in Theorem~\ref{examples}.

\subsection{Notation}
We use the Fourier transform with phase $-2\pi i x\xi$ on the line.
The circle $\T=\R/L\Z$ carries Haar probability measure. Its characters
are $e_n(x)=\exp(2\pi i nx/L)$. Integrals against the weight in $y$ use
Lebesgue measure unless a normalized average is indicated. We use complex
scalars and pair the output with $h$ without conjugation. Thus a Fourier
coefficient of $h$ in a trilinear sum has index $-r-s$. We write $\lesssim$
for an inequality up to a fixed factor and indicate variable dependencies
by subscripts.

\section{Local reductions}\label{sec:reduction}
\subsection{Weights and the tensor norm}
Write $T_w$ for \eqref{operator} with $\tau$ replaced by a weight $w$
supported in the same bounded interval. By Cauchy--Schwarz,
$$
 |T_w(f,g)(x)|^2\le\nn g_2^2\int |w(y)|^2|f(x+\alpha(y))|^2\,dy .
$$
Integration gives
\begin{equation}\label{weight}
       \nn{T_w(f,g)}_2\le\nn w_2\nn f_2\nn g_2 .
\end{equation}
On $\T$ the bound has the extra factor $\sqrt L$ if the support of $w$
is inside one period.

Each of the three properties passes from $\tau$ to $w=\tau b$ for bounded
measurable $b$. Indeed multiplying by $\exp(2\pi ity)$ amounts to modulating
$g$ and the output in opposite directions. On $\T$ use $t\in L^{-1}\Z$.
Approximate $b$ in $L^2(|\tau|^2dy)$ by finite sums of these characters
and use \eqref{weight}. The properties are closed under finite sums and
operator norm limits. In particular we may restrict to arbitrary measurable
sets. Conversely a countable measurable partition suffices since the norm
of the contribution from its tail tends to zero. All these observations
also hold for bounded measurable initial weights with compact support.

The Hilbert tensor norm would change the question even for the parabola
with nonzero $\tau$.
Suppose that compactness held on the Hilbert tensor product, identified
with $L^2(\R^2)$. It would persist after multiplying $\tau$ by a smooth
cutoff in $y$, by Fourier inversion. Indeed the modulated copies of a
compact operator vary continuously in operator norm, by approximation
by finite rank operators and strong continuity of the modulations and
their adjoints. Choose a short interval where $\tau\ne0$ and
$1-\alpha'$ is bounded away from zero. After localization the map
$(x,y)\mapsto(u,v)=(x+\alpha(y),x+y)$ is one-to-one there. On its image,
with $0<x<1$, put $F_n(u,v)=e^{2\pi i n x}\overline{w(y)}$ for the
localized weight $w$, and put $F_n=0$ elsewhere. These are bounded in
$L^2(\R^2)$ and their images are a nonzero multiple of the orthogonal
characters on $[0,1]$. The formula extends to these inputs by the change
of variables and density of simple tensors. This excludes Hilbert tensor
compactness in the quadratic example of~\cite{B}.

\subsection{Weak convergence and periodicity}
On the line, $(\KK)$ gives compactness on every compact interval by
translation invariance and finite coverings. Each $(\DD_r)$ is equivalent
to local $L^r$ convergence to zero of $T(f_j,g_j)$ whenever $f_j$ tends
weakly to zero in $L^2$ and $g_j$ is bounded in $L^2$.
Indeed bounded inputs escaping to high frequencies are weakly null.
Conversely, truncate $f_j$ at a fixed frequency. The low frequency
projection followed by restriction to the compact interval of relevant
input values is Hilbert--Schmidt. Thus this part tends to zero locally
in $L^2$, and \eqref{weight} applies after restriction. The remaining part
is controlled by \eqref{decay}.

On $\T$ we use the full output norm, with integer frequencies in
\eqref{decay}. The same equivalence follows from the finite rank of the
low frequency projection. Each property on the line is equivalent to its
circle version. For an output interval of length one, all the input values
needed for both functions lie in a common interval of length less than $L$.
Line inputs on that interval may be restricted and extended by zero into
one period. Circle inputs may be unfolded onto it and set to zero elsewhere
on the line. These bounded linear maps preserve weak convergence, with
a fixed change of normalization. Apply the local property on each such
interval, using a finite cover of the circle in one direction.

Let $\Pi_H$ be the output projection onto a set $H\subset\Z$ on $\T$.
Compactness is equivalent to
\begin{equation}\label{tail}
           \nn{\Pi_{H_R}T}_{L^2\times L^2\to L^2}\longrightarrow0.
\end{equation}
This follows from uniform convergence of the low frequency projections
on compact sets and their finite rank. It is also equivalent to uniform
vanishing of the trilinear form against weakly null output tests in $L^2$.

\subsection{Comparing compactness and decay}
\begin{proposition}\label{weak}
For $C^1$ maps, $(\DD_1)$ and $(\DD_2)$ are equivalent and imply $(\KK)$.
If $(\KK)$ holds, either decay property is equivalent to
\begin{equation}\label{raj}
                (\alpha(y)-y)_*(|\tau(y)|\,dy)\ \text{being Rajchman}.
\end{equation}
In particular $(\KK)$ implies both decay properties if $|E_1|=0$.
\end{proposition}
\begin{proof}
On the circle each fixed character in the first input gives a compact
operator in the second. It is a modulation of convolution with an $L^1$
kernel, whose Fourier coefficients tend to zero. Finite first-input
bandwidth therefore gives a relatively compact image of the unit balls.
By approximation $(\DD_2)$ implies $(\KK)$.

To prove $(\DD_1)\Rightarrow(\DD_2)$, first restrict to short intervals
where $|\alpha'|$ is bounded below. Here $T$ maps the unit balls to a
bounded subset of $L^\infty$ by Cauchy--Schwarz and change of variables.
It remains to treat $E_0$. Restrict further to a short interval where
$|1-\alpha'|$ is bounded below and write $w$ for the restricted weight.
We can use $(\DD_1)$ with $|w|$. Testing it on $(e_n,1)$ shows that
the Fourier coefficients of the positive measure
$\mu=\alpha_*(|w(y)|\,dy)$ on $\T$ tend to zero. Consequently convolution
with $\mu$, or its reflection, is compact on $L^2$.

For a second input $b$ we have
$$
             \nn{T_w(f,b)}_2\lesssim\nn b_1\nn f_2 .
$$
Indeed apply Cauchy--Schwarz with weight $|w(y)b(x+y)|$ to the factors
$f(x+\alpha(y))$ and $h(x)$ in the trilinear integral. For the first
square use $u=x+\alpha(y)$ and integrate $|b(u+y-\alpha(y))|$ in $y$.
For the other square use translation. Thus truncating $g$ at height $M$
costs $O(1/M)$ on the unit balls. For the truncated input the modulus of
the output with the original complex weight $w$ is at most
$M\int |f(x+t)|\,d\mu(t)$. The squares of these majorants are uniformly
integrable by compactness on $L^2$. For fixed $M$ the $L^1$ decay thus
gives $L^2$ decay. Now let $M\to\infty$. The reverse implication is
immediate on compact intervals.

On the line, test $(\DD_1)$ for $|\tau|$ on opposite modulations of
fixed cutoff functions equal to one on the relevant intervals. The first
input tends weakly to zero as the real modulation frequency tends to
infinity in modulus. This proves \eqref{raj}. Conversely every finite
measure absolutely continuous with respect to a compactly supported
Rajchman measure is Rajchman, by approximating its density in $L^1$ by
linear combinations of characters. Thus for each fixed integer $m$,
$$
 \int \tau(y)e_k(\alpha(y)-y)e_m(y)\,dy\longrightarrow0
                       \quad(|k|\to\infty).
$$
This implies uniform decay of the $m$th output coefficient for high first
inputs by Cauchy--Schwarz on the frequency pairs $(k,m-k)$.
Use \eqref{tail} for the remaining output frequencies. If $|E_1|=0$,
the measure in \eqref{raj} is absolutely continuous by local change of
variables on a countable cover of the noncritical set.
\end{proof}

\section{The part with no level sets of positive measure}\label{sec:four}
\subsection{An additive lemma}

\begin{lemma}\label{affine}
Let $F$ be continuous on a bounded open interval and $S$ a measurable
subset. Suppose there is a set of positive three-dimensional measure
of triples $(x,y,t)$ for which $x,x+t,y,y+t$ belong to $S$ and
$$
                   F(x+t)-F(x)=F(y+t)-F(y).
$$
Then $F$ agrees with an affine function on a subset of $S$ of positive
measure.
\end{lemma}
\begin{proof}
Take a density point and a sufficiently small cube $I\times J\times H$
of side $b$ about it where the relative measure exceeds $1-10^{-6}$.
All arguments of $F$ stay in a compact subinterval. For a subset $H'$
of $H$ of relative measure at least $1-10^{-3}$, each $t\in H'$ admits
a number $d_t$ such that
$$
     x,x+t\in S,\quad F(x+t)-F(x)=d_t
$$
for all $x\in I$ outside a set of measure at most $10^{-3}b$.
This follows by choosing a good $y$ section for each such $t$.

For $|s|<b/8$ choose $t,t+s\in H'$. Use the equation for $t+s$ at $x$
and that for $t$ at $x+s$. On $I\cap(I-s)$, with exceptions of measure
at most $2\cdot10^{-3}b$, we get
$$
 x,x+s\in S,\quad F(x+s)-F(x)=d_{t+s}-d_t=:D(s).
$$
The value of $D(s)$ is unique by overlap. Comparing two such equations
at a common point proves continuity by uniform continuity of $F$.
For $|r|,|s|,|r+s|<b/8$ the equations for $s,r+s$ at $x$ and for $r$
at $x+s$ hold simultaneously for some $x$, by the same measure estimates.
Hence $D(r+s)=D(r)+D(s)$. Local additivity and continuity give $D(s)=cs$.
Fubini now gives an $x$ for which $F(x+s)-c(x+s)=F(x)-cx$ and $x+s\in S$
on a set of $s$ of positive measure.
\end{proof}

\subsection{A fourfold integral}
We work in a short coordinate interval on $\T$. All arcs used for a
difference variable have length less than $L/10$, with fixed lifts to
the line. We can shorten them to keep the images under the smooth
changes of variables in single coordinate intervals as well.

\begin{lemma}\label{box}
Suppose $\beta\in C^1$ on such an interval and both $|\beta'|$ and
$|1-\beta'|$ are bounded below by positive constants. Let $w$ be a bounded
weight vanishing off a measurable set $S$ in that interval. Suppose
$$
       F=\log\left|\frac{\beta'}{1-\beta'}\right|
$$
agrees with no affine function on a subset of $S$ of positive measure.
If $f_j\rightharpoonup0$ in $L^2(\T)$ then the operators on $L^2(\T)$
with kernels
$$
      K_{f_j}(x,z)=w(z-x)f_j(x+\beta(z-x))
$$
tend to zero in operator norm.
\end{lemma}

\begin{proof}
Write $U(x,z)=x+\beta(z-x)$. The fourth power of the operator norm
is at most the squared Hilbert--Schmidt norm of $K_fK_f^*$, namely
\begin{equation}\label{four}
 \int K_f(x_1,z_1)\overline{K_f(x_2,z_1)}
     K_f(x_2,z_2)\overline{K_f(x_1,z_2)}\,dx_1\,dx_2\,dz_1\,dz_2 ,
\end{equation}
where circle integrals use probability measure. All four kernels have
Hilbert--Schmidt norm $O(\nn f_2)$, also after taking absolute values.

Consider the map to the four values $U(x_i,z_j)$, $1\le i,j\le2$.
With $y_{ij}=z_j-x_i$ the nonzero derivative entries in the corresponding
row are $1-\beta'(y_{ij})$ and $\beta'(y_{ij})$. The determinant has
two terms. Its vanishing implies
$$
 F(y_{11})+F(y_{22})=F(y_{12})+F(y_{21}).
$$
Since the four differences are in one short arc their parallelogram
relation holds on the line. Three of them are free coordinates, together
with one translation variable. By Lemma~\ref{affine}, the determinant
is nonzero almost everywhere on the region where all four $y_{ij}$ lie
in $S$.

We justify removing a small part of this region uniformly for
$\nn f_2\le1$. For $b=|f|\ind_{\{|f|>M\}}$ the positive kernel
$|w(z-x)|b(U(x,z))$ has operator norm $O(\nn b_1)=O(1/M)$ by the
Schur test, using the two derivative bounds. The absolute integral
in \eqref{four} with one such tail is $O(1/M)$, by bounding two factors
in Hilbert--Schmidt norm and the other two in operator norm. This holds
also on any restricted integration region, by positivity. When all four
values of $|f|$ are at most $M$, a region of measure $\delta$ costs
$O(M^4\delta)$. First choose $M$ large, then $\delta$ small.

By inner regularity retain a compact subset of the nonsingular region
with arbitrarily small loss. On that subset use the original untruncated
inputs. Finitely many inverse function charts show that the pushforward
of the restricted product of weights has a bounded density. In the four
image variables the tensor product of $f_j,\bar f_j,f_j,\bar f_j$ tends
weakly to zero in the product $L^2$ space, by density of products of
test functions and the uniform norm bound. Thus the retained integral
tends to zero, proving the lemma.
\end{proof}

\subsection{Changing the distinguished input}

\begin{proof}[Proof of Theorem~\ref{nonatomic}]
Suppose first that \eqref{X} fails. By Section~\ref{sec:reduction}
we may restrict the weight to the equality set and replace it by its
absolute value there. In the trilinear form use
$$
 f(u)=\exp(iN e^{cu}),\quad g(z)=\exp(-iN A e^{cz}),\quad
 h(x)=\exp(-iN B e^{cx}),
$$
with fixed interval cutoffs, taking $x\in[0,1]$ and including all relevant
input values. The phases cancel exactly. Both $f$ and $h$ are weakly
null by monotone substitution and the Riemann--Lebesgue lemma. The
integral stays positive, contradicting both compactness and decay.

Assume \eqref{X}. We prove sufficiency for any bounded measurable weight
on the part of $U$ left after removal of all $E_a$ with $a\in\mathcal A$.
This will also be used in Theorem~\ref{general}. We may work on short
intervals where $|\alpha'|$ and $|1-\alpha'|$ are bounded below, since
the two exceptional level sets have been removed up to null sets.

Put $z=x+y$ and take $\beta=\alpha$ in Lemma~\ref{box}. Remove the
positive-measure equality sets for
\begin{equation}\label{odds}
              \log\left|\frac{\alpha'}{1-\alpha'}\right|=cy+b.
\end{equation}
There are at most countably many, since distinct lines meet in at most
one point. On the remainder Lemma~\ref{box} gives $(\DD_2)$ by testing
against $g(z)$ and $h(x)$. Thus $(\KK)$ holds there.

Fix one of the removed sets. The signs of both derivatives in the ratio
are fixed on our interval. Since there are no slope levels of positive
measure on the part under consideration, $c\ne0$. For some $A\ne0$,
\begin{equation}\label{logistic}
             \frac{\alpha'}{1-\alpha'}=Ae^{cy}
\end{equation}
on this set. We now use $u=x+\alpha(y)$ and $z=x+y$ as the independent
variables. With $t=z-u=y-\alpha(y)$ and inverse $y=y(t)$, the output
coordinate and transformed weight are
$$
 x=u+\beta(t),\quad \beta(t)=-\alpha(y(t)),\quad
 w_2(t)=\frac{w(y(t))}{|1-\alpha'(y(t))|}.
$$
Here $\beta'/(1-\beta')=-\alpha'(y(t))$. Both derivatives required by
Lemma~\ref{box} stay away from zero on a sufficiently short interval.
If the affine obstruction in this lemma occurred, on a positive-measure
subset of \eqref{logistic} we would have
\begin{equation}\label{second}
                  \log|\alpha'(y)|=d(y-\alpha(y))+b'.
\end{equation}
At an accumulation point in that subset take difference quotients along
it. By \eqref{logistic} the derivative of the left side along the subset
is $c(1-\alpha')$, and by \eqref{second} it is $d(1-\alpha')$. This
argument only differentiates the explicit expression for $\alpha'$ on
the subset. Hence $d=c$. Substitution gives
$e^{c\alpha(y)}=C|1+Ae^{cy}|$ there with $C>0$. The expression inside
the absolute value has fixed sign by \eqref{logistic}. This contradicts
\eqref{X}. Applying Lemma~\ref{box} with $h$ as the weakly null factor
gives $(\KK)$. Proposition~\ref{weak} yields both decay properties,
and the countable decomposition completes the proof.
\end{proof}

\section{The frequency tests on a slope level}\label{sec:packets}

\subsection{Concentration of the symbol}
Fix $a\in\mathcal A$, set $w=\tau\ind_{E_a}$ and write
$\delta(y)=\alpha(y)-ay$. Recall $b_a$ from \eqref{entries}. We allow
positive integer widths $W_N\to\infty$ with $W_N=o(N)$.

\begin{lemma}\label{taillemma}
For smooth $\alpha$ and $W_N=\lceil N^\rho\rceil$, $0<\rho<1$,
\begin{equation}\label{strip}
       \sup_{N\le|r|<2N}\sum_{|s+ar|>W_N}|b_a(r,s)|^2\longrightarrow0.
\end{equation}
For $\alpha\in C^1$ this holds with
\begin{equation}\label{width}
 W_N=\left\lceil N^{1/2}+N\sqrt{\omega(LN^{-1/2})}\right\rceil ,
\end{equation}
where $\omega$ is a modulus of continuity for $\alpha'$ on a compact
neighbourhood of the support.
\end{lemma}
\begin{proof}
At almost every point of $E_a$ all positive order derivatives of
$\delta$ vanish in the smooth case. Otherwise a first nonzero Taylor
coefficient of $\delta'$ at a density point would isolate its zero.
Consequently for each integer $m$ and almost every such $y$,
$|\delta(y+t)-\delta(y)|\le C_m|t|^m$ for small $t$, uniformly in $y$.
Choose $m>1/\rho$. For the $C^1$ case use $|t|\omega(|t|)$ instead.
For either choice of width,
$$
 \sup_{|t|\le L/W_N}\ \mathop{\rm ess\,sup}_{y\in E_a}
             N|\delta(y+t)-\delta(y)|\longrightarrow0 .
$$
In \eqref{width} this follows from $W_N\ge N^{1/2}$ and
$(N/W_N)\omega(LN^{-1/2})\to0$.

Let $l_r$ be a nearest integer to $ar$. On a period containing the support
in its interior form
$$
 u_r(y)=w(y)e_r(\delta(y))\exp(2\pi i(ar-l_r)y/L).
$$
The preceding estimate and translation continuity of $w$ in $L^2$ imply
$\nn{u_r(\cdot+t)-u_r}_2=o(1)$ uniformly for $|t|\le L/W_N$
and $N\le|r|<2N$. Indeed the variation of the weight is handled first,
leaving a phase difference multiplied by $w(y)$. Average the squared
norm over $0\le t\le L/W_N$. In Parseval's identity the average of
$|e_k(t)-1|^2$ is bounded below by a positive constant for $|k|\ge W_N/2$.
Since $b_a(r,s)=L\widehat u_r(-s-l_r)$, this proves \eqref{strip}.
\end{proof}

\subsection{Recovering a finite norm from a moment}
Let $B_a(n,H)$ be the maximum of $P_{a,n,H}^{1/2}$ from \eqref{form}
on the two complex Euclidean unit spheres.

\begin{lemma}\label{moment}
For all $n,a,H$,
$$
              2^{-3/2}B_a(n,H)\le F_a(n,H)\le B_a(n,H).
$$
\end{lemma}
\begin{proof}
Take $X,Y$ independent and uniform on the spheres. The coefficient
rule gives $F_a(n,H)^{2d}=\av P_{a,n,H}^d$.
Indeed independent coordinate rotations kill unbalanced monomials.
For a uniform vector $X$ in complex dimension $m$ and $|u|=d$,
$$
 \av|X^u|^2=\frac{\prod_i u_i!}{m(m+1)\cdots(m+d-1)} .
$$
This follows by writing a standard complex Gaussian vector as an
independent radius times $X$. The squared coordinate moduli are independent
mean-one exponentials and the squared radius has gamma density of shape $m$.
This proves the upper bound.

For nonzero maximum project the bilinear output onto its unit direction
at a maximizing pair. The result is a scalar bilinear polynomial $p$.
Rotate both spheres so that the pair is the first basis vector on each.
In $p^d$ the coefficient of $X_1^dY_1^d$ has modulus $B_a(n,H)^d$.
Orthogonality of the monomials gives
$$
 F_a(n,H)^{2d}\ge\av|p|^{2d}
 \ge B_a(n,H)^{2d}
    \left[\binom{|I|+d-1}{d}\binom{|J|+d-1}{d}\right]^{-1}.
$$
The product of binomial coefficients is at most $2^{3d}$ by the choice
of $d$. The zero case is immediate.
\end{proof}

\subsection{Summing the frequency intervals}

\begin{proof}[Proof of Theorem~\ref{general}]
Theorem~\ref{nonatomic} and its proof handle the complement of the
positive-measure slope levels. By localization it remains to consider
one $E_a$ at a time. On the circle the trilinear form for that piece is
$$
      \sum_{r,s}b_a(r,s)\widehat f(r)\widehat g(s)\widehat h(-r-s).
$$
We may first take trigonometric polynomials. For any array $b$,
\begin{equation}\label{rows}
 \sum_{r,s}|b(r,s)f_r g_s h_{-r-s}|
 \le\sup_r\left(\sum_s|b(r,s)|^2\right)^{1/2}
        \nn f_{\ell^2}\nn g_{\ell^2}\nn h_{\ell^2}.
\end{equation}
This is Cauchy--Schwarz applied to the two arrays $b(r,s)f_r$ and
$g_s h_{-r-s}$.

The quantity $B_a(n,H)$ is the norm on the two input intervals in
\eqref{form} with output projected onto $H$. Thus $(\DD_2)$ implies
\eqref{all} by Lemma~\ref{moment}. If $a\ne1$ the output frequencies in
each rectangle satisfy
$$
       |r+s|\ge |1-a|\,|n|-(3+|a|)W_N .
$$
Therefore $(\KK)$ also implies the full test at that slope.
For $a=1$, \eqref{tail} implies \eqref{one}.

For sufficiency take the first input supported on $|r|\ge N_0$, where
$N_0$ is dyadic. In each of the positive and negative dyadic intervals
$N\le |r|<2N$, partition the integers in order of increasing modulus into
blocks of length $W_N$ with a possibly shorter last block. Let $n$ be
the first integer of each block. For $r$ in that block every $s$ with
$|s+ar|\le W_N$ lies in $J_{a,n}$. Hence we may restrict $s$ to $J_{a,n}$
at a total cost $o(1)$ on the three unit balls as $N_0\to\infty$,
uniformly in the output projection. Indeed the whole discarded array
is controlled at once by \eqref{rows} and \eqref{strip}.

On each block use the full rectangle norm $B_a(n,H)$, retaining only
the block in the first input, $J_{a,n}$ in the second, and frequencies
in $-(I_n+J_{a,n})$ for the test function. If $a\ne0$, the intervals
$J_{a,n}$ have bounded overlap, with a bound depending on $a$. In one
dyadic interval their centres have spacing $|a|W_N$ and their lengths
are $O_a(W_N)$. Across dyadic intervals their frequencies have size
comparable to $|a|N$ for sufficiently large $N$. When $a=0$ use instead
the bounded overlap of $I_n+J_{a,n}$, whose centres are $n$.
Cauchy--Schwarz over the blocks for the first input and the bounded
overlap factor gives
\begin{equation}\label{blocks}
 \nn{\Pi_H T_w(f,g)}_2
 \le \left(C_a\sup_{|n|\ge N_0} B_a(n,H)+o(1)\right)\nn f_2\nn g_2 .
\end{equation}
The third factor in the sum of trilinear estimates was bounded by its
full norm. There is no summation of the errors over dyadic scales.

For $H=\Z$, \eqref{all} and Lemma~\ref{moment} now give $(\DD_2)$ and
hence $(\KK)$. In the remaining case $a=1$, first choose $R$ in
\eqref{one}, then $N_0$ in \eqref{blocks} with $H=H_R$. This controls
the first input tail. The finitely many remaining first input frequencies
give a compact map, so increasing $R$ further controls them as well and
preserves the tail bound. This proves \eqref{tail}. Proposition~\ref{weak}
completes both equivalences. The proof works unchanged for $C^1$ maps
with \eqref{width}.
\end{proof}

The outer limit in \eqref{one} matters. When $\alpha(y)=y$, write
$b_m=\int\tau(y)e_m(y)\,dy$. Then $b_1(r,s)$ in \eqref{entries} equals
$b_{r+s}$, with the subscript on the left indicating slope one.
For every fixed $R$ there is some $|m|>R$ with $b_m\ne0$, since the
nonzero periodic weight vanishes on an arc. The pair $r=n$, $s=m-n$
gives a lower bound $|b_m|$ for $B_1(n,H_R)$ for large $|n|$.
Yet Cauchy--Schwarz gives $B_1(n,H_R)\le\nn{(b_m)_{m\in H_R}}_{\ell^2}\to0$
uniformly in $n$.

\section{A compact example with a large slope level}\label{sec:positive}
\subsection{The common construction}
We now prove Theorem~\ref{examples}. Starting from $[0,1]$, at step $j\ge1$
remove from the centre of every remaining interval an open interval of
length $4^{-j}$. Let $E_j$ be the union of the $2^j$ closed intervals
left at this stage and $E=\bigcap_j E_j$. Thus $|E|=1/2$,
$|E_j\setminus E|=2^{-j-1}$ and the level $j$ intervals have length at
most $2^{-j}$. For $y\in E$, denote its interval by $I_j(y)$.

Put
$$
 a_j=2^{-j^2},\quad L_j=2^{2j+1}=a_j/a_{j+1}.
$$
For each level $j$ interval $I$ set $b_I=0$ for a left child and $b_I=1$
for a right child. Let $U_I$ be independent random variables with values
in $\{0,\ldots,L_j-1\}$. Their laws will differ in the two examples.
Define
\begin{equation}\label{digits}
 d_I=a_j(3b_I+U_I/L_j),\quad
 \phi_p(y)=\sum_{l=1}^p d_{I_l(y)},\quad
 \phi(y)=\sum_{l\ge1}d_{I_l(y)}\quad(y\in E).
\end{equation}
We regard $\phi_p$ as constant on each whole interval of $E_p$.
If two points first separate at level $j$, their values under $\phi$
have the same ordering as the points and differ by between $a_j$ and
$5a_j$, since $4\sum_{l>j}a_l<a_j$. In particular $\phi$ is injective
on $E$.

On a complementary interval $(u,v)$ interpolate the endpoint values
by the increasing function
$$
 H(t)=\frac{e^{-1/t}}{e^{-1/t}+e^{-1/(1-t)}},\quad t=\frac{y-u}{v-u}.
$$
Thus $\phi(y)=\phi(u)+(\phi(v)-\phi(u))H(t)$. Extend by constants beyond
$[0,1]$. For any positive integer $s$ the $s$th derivative on a gap at
level $j$ is bounded by $C_s2^{-j^2+2js}$ and vanishes at either end.
On $E$ the first separation estimate gives
$|\phi(y)-\phi(z)|\le C_s|y-z|^s$ for every $s$ since the separating gap
has length $4^{-j}$. These estimates imply smoothness with all positive
order derivatives zero on $E$. Indeed for the first difference quotient
from a point of $E$ to a point in a gap, insert the intervening endpoint
and use the mean value theorem inside the gap. For each successive
derivative extend by zero on $E$ and repeat the same argument. The
derivative bounds tend to zero on shrinking gaps and endpoint flatness
handles any fixed gap.

Take $\alpha(y)=2y+\phi(y)$. Its derivative is two on $E$ and greater
than two in the gaps. On each gap it is analytic and nonaffine. It cannot
satisfy the exponential identity there since the derivative of such a
model is strictly monotone while the two endpoint slopes agree.
A positive-measure equality set in a gap would give an identity by
analyticity. On $E$ itself, differentiation at accumulation points
forces an affine model to have slope two, contradicting injectivity of
$\phi$, and excludes any nondegenerate exponential model. In the gaps
all slope levels are null, so Theorem~\ref{nonatomic} and localization
apply. It remains to study the weight $\ind_E$.

\subsection{A uniform estimate for the random phases}
For the positive example take all digits $U_I$ uniform.
For a bounded function $w$ on $\T$ write
$$
 \|w\|_{U^3}^8=\av_{y,h_1,h_2,h_3\in\T}
 \prod_{\omega\in\{0,1\}^3}\mathcal C^{|\omega|}
                w(y+\omega\cdot h),
$$
where $\mathcal C$ is conjugation and the average uses Haar probability
measure. The expression is nonnegative by averaging last in $h_3$
to form a squared modulus after integration in $y$.
Fix a deterministic period $L$ large enough for every realization in
\eqref{digits}. For $\lambda=2\pi n/L$ group nonzero integers by
\begin{equation}\label{level}
                \pi\le|\lambda|a_j<\pi L_j.
\end{equation}
These groups cover all sufficiently large frequencies.
Let $p=\lceil3\sqrt j\rceil$ and take a level $p$ interval $I$.
Define $w_I(y)=\ind_{E\cap I}(y)e^{i\lambda\phi(y)}$, extended by zero
on the rest of the period.

\begin{lemma}\label{cube}
Almost surely for all sufficiently large $j$, simultaneously for all
$n$ in \eqref{level} and all such $I$,
$$
                       \|w_I\|_{U^3}\le2^{-j/32}.
$$
\end{lemma}
\begin{proof}
For any $l$ put
$$
 D_l(t)=L_l^{-1}\sum_{u=0}^{L_l-1}e^{itu/L_l}.
$$
Write $t=|\lambda|a_j$. At least one of the two indices $l=j,j-1$ satisfies
$|D_l(|\lambda|a_l)|\le C2^{-j/2}$. Indeed if $|\sin(t/2)|\le2^{-j/2}$
use $|D_j(t)|\le\pi|\sin(t/2)|/t$ by \eqref{level}. Otherwise use
$|D_{j-1}(tL_{j-1})|\le1/(L_{j-1}|\sin(t/2)|)$.

Condition on all digits outside the chosen level $l$. Two distinct
vertices of the integration cube are independent uniform points of $\T$:
their difference contains a step with coefficient $1$ or $-1$, and the
base point is uniform. The probability that any pair is in the same
level $l$ interval is $O_L(2^{-l})$ by summing the squared interval
lengths. On the other cubes giving a nonzero integrand the eight random
digits used are independent. The fixed left and right labels give factors
of modulus one. Hence the conditional mean of $\|w_I\|_{U^3}^8$ is
$O_L(2^{-j}+(C2^{-j/2})^8)$.

Changing a single digit at level $l$ changes this integral by at most
$C_L2^{-l}$, by the measure of the cubes with a vertex in that interval.
We use the bounded differences estimate for independent variables with
individual changes bounded by $c_i$. The probability of an absolute
deviation larger than $u$ from the mean is at most
$2\exp(-2u^2/\sum_i c_i^2)$. To recall the proof, expose the variables
in order. Each conditional expectation increment has conditional mean
zero and range of length at most $c_i$. Its conditional log moment
generating function at $s$ is at most $s^2c_i^2/8$, since the second
derivative is a tilted variance bounded by $c_i^2/4$. Iterate and
optimize the exponential Markov bound on both tails.

For large $j$ the probability that the integral exceeds $2^{-j/4}$ is
therefore at most $2\exp(-c_L2^{j/2})$. There are at most
$\exp(O_L(j^2))$ frequency and interval choices, so Borel--Cantelli
proves the lemma.
\end{proof}

\subsection{From the phase estimate to compactness}
On the probability circle we use the inequality
\begin{equation}\label{CS}
 \left|\av_{x,y} w(y)F(x+2y)G(x+y)H(x)\right|
       \le \nn w_{U^3}\nn F_\infty\nn G_\infty\nn H_\infty .
\end{equation}
Normalize the three suprema to one. Apply Cauchy--Schwarz successively
in the coordinates $x+by$ for $b=0,1,2$. At each step hold that coordinate
and all previous shift parameters fixed. The copies of the corresponding
factor are then independent of $y$ and can be discarded. Expanding the
remaining squared average introduces a new shift
$(x,y)\mapsto(x-bh,y+h)$ with $h$ uniform. After three steps the eighth
power is bounded by the cube average. For $\nn w_\infty\le1$ and three
$L^2$ unit inputs this gives
\begin{equation}\label{trunc}
 \left|\av_{x,y} w(y)F(x+2y)G(x+y)H(x)\right|
                  \le M^3\nn w_{U^3}+3/M .
\end{equation}
Indeed truncate each input at height $M$. Holding the argument of the
discarded factor fixed, the other two arguments individually have uniform
distribution since multiplication by a nonzero integer preserves Haar
measure. Cauchy--Schwarz bounds their product integral by one, and the
tail has $L^1$ norm at most $1/M$.

We apply the proof of \eqref{blocks} to the groups in \eqref{level},
with width $W_j=2^{5j}$ on each group. For the analogue of \eqref{strip}
approximate $\ind_E e^{i\lambda\phi}$ by the step function
$\ind_{E_{j+1}}e^{i\lambda\phi_{j+1}}$. The $L^2$ error is at most
$C_L(2^{-j/2}+a_{j+2}/a_{j+1})$. Its total variation is $O(2^j)$,
so its Fourier tail beyond $W_j$ has $L^2$ norm $O_L(2^j/\sqrt{W_j})$
by integration by parts. Here the central frequency shift is exactly
$2n$. Thus the discarded row error tends uniformly to zero.
Partition each group separately into blocks of length $W_j$ as before.
The second input intervals have bounded overlap within each group.
Since $W_j=o(a_j^{-1})$, only adjacent high groups can have intersecting
second input intervals on the same half-axis. This justifies the same
summation as in \eqref{blocks}.

For a first input in one such block write $f=e_n F$ with
$\widehat F$ supported in $[-W_j,W_j]$. On a level $p$ interval $I$
replace $\phi(y)$ inside $F$ by $t_I=\phi_p|_I$, leaving the carrier
unchanged. The total $L^2$ output error over all intervals is
$O_L(W_j a_{p+1})$ on the unit balls. Indeed for each $y$ the translation
error in the $L^2$ norm of $F$ has this bound by Parseval, and
Cauchy--Schwarz in $y$ as in \eqref{weight} gives the assertion.
Each remaining trilinear integral has the form in \eqref{trunc} with
$w=w_I$ and first factor $e_n(s)F(s+t_I)$ at $s=x+2y$,
up to the fixed normalization of $dy$. By Lemma~\ref{cube}, the total
is bounded by
$$
              C_L2^p(M^3 2^{-j/32}+3/M)=o(1)
                 \quad\text{for }M=2^{j/150}.
$$
We have proved $(\DD_2)$ for $\ind_E$ almost surely. Localization,
Proposition~\ref{weak} and the gap argument prove all three properties
for $\alpha_+$, simultaneously for the weights in Theorem~\ref{examples}.

\section{A noncompact example with decay in every fixed direction}\label{sec:negative}

\subsection{A bias at sparse levels}
Keep \eqref{digits}, changing the digit laws only at levels $j$ that
are powers of two. Write $c_I$ for the midpoint of a level $j$ interval
and $N_j=2^{\lfloor5j/6\rfloor}$. At these levels put
\begin{equation}\label{bias}
 \Pr(U_I=u)=\frac1{L_j}
      \left(1+\frac12\cos(2\pi u/L_j-2\pi N_j c_I)\right)
                      \quad(0\le u<L_j).
\end{equation}
All digits remain independent. For real $\lambda,\eta$ write
$$
       J(\lambda,\eta)=\int_E e^{i\lambda\phi(y)+i\eta y}\,dy .
$$
For $k=\lfloor2j/3\rfloor$ let $\mathcal F_k$ be the information up to
level $k$. Almost surely,
\begin{equation}\label{concentration}
 J(\lambda,\eta)=
 \int_E e^{i\lambda\phi_k(y)+i\eta y}
             \prod_{l>k}\av e^{i\lambda d_{I_l(y)}}\,dy+o(1)
\end{equation}
uniformly for $0\le\lambda\le\pi/a_{j+1}$ and $|\eta|\le2\pi 2^j$.
The integral on the right is the conditional expectation given
$\mathcal F_k$, by independence and bounded convergence. Conditional on
$\mathcal F_k$ the descendant families of the $2^k$ intervals are
independent. Changing one family costs at most $2^{1-k}$. Applying the
bounded differences estimate in Lemma~\ref{cube} to the real and imaginary
parts gives a tail bound $4\exp(-c2^{k/2})$ for error $2^{-k/4}$.
Both functions of $(\lambda,\eta)$ are uniformly Lipschitz since $\phi,y$
are uniformly bounded. A mesh of step $2^{-k}$ has $\exp(O(j^2))$
points, proving \eqref{concentration} by Borel--Cantelli.

Write $t_l=\lambda a_l$, $b_l=b_{I_l(y)}$. The $l$th expectation is
$e^{3it_l b_l}D_l(t_l)$ at ordinary levels. At a biased level it is
$e^{3it_l b_l}$ times
\begin{equation}\label{shifts}
 D_l(t_l)+\tfrac14 e^{-2\pi iN_l c_{I_l(y)}}D_l(t_l+2\pi)
          +\tfrac14 e^{2\pi iN_l c_{I_l(y)}}D_l(t_l-2\pi).
\end{equation}

\subsection{Fourier decay for fixed slopes}
We show $J(\lambda,0)\to0$. By conjugation take $\lambda>0$ and choose
$j$ by \eqref{level}, now allowing all real frequencies. Put $t=t_j$.
The contribution of the unshifted term $D_j(t)$ tends to zero uniformly.
If $|\sin(t/2)|\le2^{-j}$ use $|D_j(t)|\le\pi|\sin(t/2)|/t$.
Otherwise all the geometric sums at level $j-1$, including possible
shifts, are $O(2^{-j})$. Indeed the sines in their denominators are
$|\sin(t/2+\theta)|$ with $\theta=0$ or $\pm\pi/L_{j-1}$, which are
at least $2^{-j-1}$ for large $j$.

Suppose $j$ is a biased level. We must estimate the two shifted terms in
\eqref{shifts}. On $\pi\le t<\pi L_j$ we have
$|D_j(t\pm2\pi)|\le C/(1+t)$, by the trivial bound for bounded $t$ and
the geometric sum otherwise. The product after level $j$ differs from
one by $O(\lambda a_{j+1})=O(t/L_j)$, so deleting it in these terms
costs $O(1/L_j)$. Replacing $c_{I_j(y)}$ by $y$ costs $O(N_j2^{-j})$.

There are no biased levels between $k$ and $j$ for large biased $j$.
To handle the spatial dependence of the left and right labels, put
$P=\prod_{l=k+1}^{j-1}D_l(t_l)$. Since $t_{l+1}=t_l/L_l$,
$$
  |D_l(t_l)|\,|e^{it_{l+1}}-1|\le2/L_l .
$$
Consequently
$$
 |P|\left|\prod_{l=k+2}^{j}e^{3it_l b_l}-1\right|
              \le6\sum_{l=k+1}^{j-1}L_l^{-1}=O(4^{-k}).
$$
The remaining spatial integrals are scalar multiples, with bounded
coefficients, of
$$
     \int_E e^{i\lambda\phi_k(y)+3it_{k+1} b_{k+1}}
                          e^{\pm 2\pi iN_j y}\,dy .
$$
Replace $E$ by $E_{k+1}$, extending the first two phases by constancy
on each interval. Integration on the intervals gives the bound
$O(2^{-k}+2^k/N_j)=o(1)$ including the replacement error.
This proves the desired decay.

Thus the image of $\ind_E\,dy$ under $\phi$ is Rajchman in the negative
example. For the positive example the same conclusion follows by testing
$(\DD_1)$ for the weight $\ind_E$ on the line with cutoff modulations
of real frequencies $\lambda,-2\lambda$ in the convention $e^{i\lambda x}$.
For either example the map $\alpha(y)-by$ has nonzero derivative on $E$
if $b\ne2$. In the gaps its derivative is nonzero almost everywhere
for every fixed $b$, by analyticity and nonlinearity. The corresponding
pieces have absolutely continuous image measures by local change of
variables. This proves part (ii) of Theorem~\ref{examples}.

\subsection{A moving pair of frequencies}
For biased levels $j$ take
$$
                \lambda_j=2\pi/a_j,\quad \eta_j=-2\pi N_j.
$$
All earlier digits contribute integer turns. The later phases sum to
$O(1/L_j)$. At level $j$, $D_j(2\pi)=D_j(4\pi)=0$ and $D_j(0)=1$,
so the only surviving term in \eqref{shifts} is the one with coefficient
$\tfrac14 e^{2\pi i N_j c_{I_j(y)}}$. It cancels $e^{i\eta_j y}$ up to
$o(1)$. We therefore have, almost surely,
\begin{equation}\label{moving}
       \int_E w(y)e^{i\lambda_j\phi(y)+i\eta_j y}\,dy
                       \longrightarrow \tfrac14\int_E w(y)\,dy
                    \quad\text{for every }w\in L^1(E).
\end{equation}
Indeed \eqref{concentration} at these frequency pairs holds also for
each bounded fixed weight, with constants depending on the weight.
Intersect the probability-one events for a countable dense family of
bounded functions in $L^1(E)$ and use the bound of one on the unweighted
integrands.

Use the two input frequencies $\lambda_j,-2\lambda_j+\eta_j$ on the line,
with cutoffs equal to one on the intervals needed for $x\in[0,1]$.
For the restricted weight $\tau\ind_E$ the output on this interval is
$e^{i(-\lambda_j+\eta_j)x}$ times the left side of \eqref{moving} with
$w=\tau$. Its modulus tends to a positive number and its frequency
escapes to infinity. The outputs are weakly null and fail to converge
in norm, contradicting $(\KK)$ for the restricted weight. By localization
this precludes $(\KK)$ for $\tau$, and Proposition~\ref{weak} excludes
both decay properties. The construction proves Theorem~\ref{examples}.

\subsection{No power gain in the compact example}
For the positive example and a weight as in Theorem~\ref{examples}, take
$y_0\in E$ with $\tau(y_0)>0$. At frequency $\lambda=2^m$ choose
$j=\lceil2\sqrt m\rceil$. The interval $I_j(y_0)$ has midpoint $c$
and length $d$ comparable to $2^{-j}$. The oscillation of $\phi$ on
the whole interval, including its gaps, is $O(a_{j+1})$ by monotonicity.
Use $f(u)=e^{i\lambda u}$ times a fixed smooth compact cutoff equal to
one on the relevant input interval. Set
$$
 g(z)=e^{-2i\lambda z}d^{-1/2}
                \psi((z-1/2-c)/d)
$$
for a nonzero nonnegative smooth $\psi$ supported in $(-1/8,1/8)$.
The input norms are bounded independently of $m$.
For $|x-1/2|\le d/8$ all contributing $y$ lie in $I_j(y_0)$ and the
remaining phase in $y$ varies by $O(\lambda a_{j+1})=o(1)$.
For large $j$, continuity gives $\tau\ge\tau(y_0)/2$ throughout the interval.
Hence $|T(f,g)(x)|\gtrsim d^{1/2}$. Cutting the first input to
$|\xi|\ge\lambda/(4\pi)$ costs $O_A(\lambda^{-A})$ in $L^2$ for each
$A>0$ by smoothness of the cutoff. By \eqref{weight} the lower bounds
of order $d^{3/2}$ in $L^1[0,1]$ and $d$ in $L^2[0,1]$ persist.
Since $\lambda^\sigma d^{3/2}\to\infty$ for every $\sigma>0$,
neither decay property admits a positive power rate in this example.

In fact no choice of finite dimensional output spaces gives a power rate.
Let $\mathcal B$ be the image of the input unit balls in $L^2[0,1]$.
For the same compact example there are constants $c_0,C_0>0$ such that
\begin{equation}\label{widthbound}
 \inf_{\dim V\le r}\ \sup_{u\in\mathcal B}\operatorname{dist}(u,V)
             \ge c_0\exp(-C_0\sqrt{\log(r+2)}).
\end{equation}
Indeed keep $j,d$ fixed and repeat the preceding test without the
frequency cutoff for all $\lambda\in[2^m,2^{m+1}]$. Normalize the inputs.
Write $I=[1/2-d/8,1/2+d/8]$, $\ell=|I|$. Among these frequencies take
the multiples of $2\pi/\ell$, numbering at least $c_1 2^m d$ for large $m$.
The functions $h_\lambda=\ell^{-1/2}\ind_I e^{-i\lambda x}$ are orthonormal.
For the corresponding outputs $u_\lambda$ we have
$
 \left|\int_0^1 u_\lambda\overline{h_\lambda}\,dx\right|\ge c_2d,\quad
 \nn{u_\lambda}_2\le C_2 .
$
For the lower bound, cancel the common carrier and rotate by the
constant phase at $y_0$. The remaining phase is uniformly $o(1)$ on
the contributing region for this entire frequency interval. The upper
bound follows from \eqref{weight}.
If all outputs were within $c_2d/2$ of an $r$-dimensional space with
orthogonal projection $P$, then $\nn{P h_\lambda}_2\ge c_2d/(2C_2)$.
Bessel's inequality would imply
$r\ge\sum_\lambda\nn{P h_\lambda}_2^2\gtrsim 2^m d^3$.
Taking $m=\lceil2\log_2(r+2)\rceil$ contradicts this for large $r$ since
$d=2^{-j-1}(1+2^{-j})$. This proves \eqref{widthbound}, with the
remaining finitely many ranks covered by monotonicity.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}